\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx}
\usepackage{needspace}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Single-Execution Tight Two-Round Adaptive Quantum-UC Oblivious Transfer from Polynomial-Modulus Plain LWE},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Adaptive security of delayed classical string oblivious transfer},
  pdflang={en}
}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{}\fi
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}\pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}\pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}\pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\fi
\ifdefined\XeTeXversion
  \makeatletter
  \font\XeTeXLink@font="[lmroman10-regular.otf]" at 1sp
  \makeatother
  \begingroup
  \newwrite\extensionmap
  \immediate\openout\extensionmap=lmex10.cmap
  \newcommand{\mapline}[1]{\immediate\write\extensionmap{#1}}
  \mapline{\csname @percentchar\endcsname!PS-Adobe-3.0 Resource-CMap}
  \mapline{/CIDInit /ProcSet findresource begin 12 dict begin begincmap}
  \mapline{/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def}
  \mapline{/CMapName /LMEX10-UCS def /CMapType 2 def}
  \mapline{1 begincodespacerange <00> <FF> endcodespacerange}
  \mapline{12 beginbfchar}
  \mapline{<00> <0028> <01> <0029> <0C> <007C>}
  \mapline{<10> <0028> <11> <0029> <12> <0028> <13> <0029>}
  \mapline{<50> <2211> <51> <220F> <58> <2211> <59> <220F> <65> <02DC>}
  \mapline{endbfchar endcmap CMapName currentdict /CMap defineresource pop end end}
  \immediate\closeout\extensionmap
  \endgroup
  \AtBeginDvi{}
\fi
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint~#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pubdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{Single-Execution Tight Two-Round Adaptive\\
  Quantum-UC Oblivious Transfer\\
  from Polynomial-Modulus Plain LWE}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\XeTeXLinkBox{\texttt{\strut qianpeng@student.unimelb.edu.au}}}}}
\date{2027-01-02}

\begin{document}
\pagestyle{myheadings}
\markright{\normalfont\small Adaptive quantum-UC string OT from Plain LWE}
\maketitle

\begin{abstract}
The network may see both messages of a two-round oblivious transfer before
the receiver learns its string. A corruption in that interval can expose either
party's entire random tape. We construct a protocol for classical strings
that tolerates adaptive malicious corruptions in either order without
erasures. Two authenticated classical messages suffice per successful
transfer. All transfers share one uniform common reference string whose
public interface the simulator supplies. The adversary and environment may
start entangled and retain quantum memory across corruptions and transfers.
Our straight-line simulator extracts choices and explains earlier messages
without replaying the interaction. Under quantum hardness of decisional Plain LWE at
$q=\widetilde{O}(n^8)\le n^{12}$, the single-execution advantage loss is
$K=4$ with no additive term. Each test uses one single-secret challenge and
at most one copy of the joint auxiliary input. We require neither random
oracles nor indistinguishability obfuscation. We directly simulate a delayed
multi-transfer service, not a channel for unknown quantum states.
\end{abstract}

\section{Between reply and delivery}\label{sec:result}

The sender has replied. The network holds both messages, but the receiver
has no output yet. In one-out-of-two oblivious transfer (OT), corrupting
the receiver now reveals its choice $b$ and the tape with which it can
already read $x_b$ from the reply. Corrupting the sender next exposes the
coins behind that very reply. In the reverse order the simulator must
explain the reply before it even knows which string the receiver chose.

The simulator sent the honest request without either input, and neither
party erases anything. Rewinding to the request would require restoring
the environment's quantum memory, which may be entangled with the
adversary. The simulator has no access to that private state. Replaying
the classical messages does not restore it.

One simulatable reference string supports straight-line extraction and
equivocation. At acceptance the simulator extracts a choice if a corrupt
receiver supplies a new array of local columns, the request's \emph{core}.
In an honest exchange the sender masks noisy votes for each bit.
Private marks determine which votes the receiver
can read. Where a vote must change, a permutation of the sender's coins
changes its mask too, leaving every transmitted bit intact.

In the universal composability (UC) comparison~\cite{Canetti,Unruh}, our
\emph{quantum-UC} guarantee covers all interleavings and corruptions of the
service in Section~\ref{sec:service} in one execution. It includes every
efficient final measurement on the environment's output and reference
system. We do not prove a general composition theorem.

\newpage
\begin{theorem}[Adaptive string OT with single-execution loss $K=4$]\label{thm:main}
In the authenticated classical-channel model of Section~\ref{sec:model}
with one simulatable common reference string (CRS), the protocol of
Section~\ref{sec:real} computationally quantum-UC realizes delayed string OT
under the quantum hardness of ordinary decisional learning with errors
(LWE) specified in Section~\ref{sec:parameters}. One independent uniform
string serves all transfers. Each successful transfer uses two ordered
sends. Corruptions may be malicious and adaptive in either order. There are
no erasures, random oracles of any kind or obfuscation. The straight-line
simulator of Section~\ref{sec:simulator} needs no session bound.

For any clocked adversary, environment with final decision, and joint
auxiliary state independent of setup and challenge, let $\Delta$ be the
absolute difference between the real and ideal decision probabilities.
Sections~\ref{sec:comparison}--\ref{sec:resources} give two tests $D_+,D_-$ with
\begin{equation}\label{eq:main}
  \Delta\ \le\ 4\max_{\sigma\in\{+,-\}}
         \operatorname{Adv}^{\mathrm{dec}}_{\mathrm{LWE}}(D_\sigma).
\end{equation}
Each test receives one ordinary single-secret classical challenge and
invokes the environment, adversary and joint auxiliary state at most once,
in the forward direction. The modulus is $q=\widetilde{O}(n^8)\le n^{12}$.
Honest decoding has negligible error.
\end{theorem}

The maximum in~\eqref{eq:main} describes alternatives, not two runs on a
single input state. One bit of nonuniform sign advice suffices to select a
test. Neither test estimates the sign or samples the environment again.
Normally the challenge has $m=O(n\log n)$ rows, independently of the number
of transfers. Section~\ref{sec:selector} treats an exceptional finite prefix
for each polynomial clock. The runtime comparison in Section~\ref{sec:resources}
is to a complete worst-case execution, not to the environment alone. The
polynomial costs are large. The zero additive term in~\eqref{eq:main} is a
statement about distinguishing advantage, not perfect correctness.

\begin{center}
\begin{minipage}{\linewidth}
\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lclllcc@{}}
\toprule
OT variant & Rounds & Setup & RO/QRO/iO & Guarantee & LWE $q$ & $K$ \\
\midrule
This work & 2 C & 1 uniform CRS & none & target & $\widetilde O(n^8)$ & 4 \\
Wu--Peng~\cite{WuPeng} & 2 C & 1 sampled CRS & none & adaptive UC & $\widetilde O(n^8)$ & 8 \\
\midrule
\cite{PVW} DDH & 2 C & reusable CRS & none & static UC & -- & -- \\
\cite{BLPV} DDH & 2 C & local CRS & none & adaptive UC & -- & -- \\
\cite{CSW} bit & 2 C & local CRS & none & adaptive UC & -- & -- \\
\cite{CSW} string & 2 C & global RO & prog. RO & adaptive UC & -- & -- \\
\cite{DGHMW} CDH & 2 C & CRS & none & static UC & -- & -- \\
\cite{Quach} & 2 C & reusable CRS & none & static UC & $n^{\omega(1)}$ & -- \\
\midrule
\cite{Unruh} OT & $5^{*}$ Q & ideal commit & none & static Q-UC & -- & -- \\
\cite{BCKM} plain & $\mathrm{poly}(\lambda)$ Q & none & none & sequential & -- & -- \\
\cite{GLSV} CRS & $O(1)$ Q & random string & none & static Q-UC & -- & -- \\
\cite{QDM} OT & 2 Q & base OT CRS & QRO & static, semi-honest R & -- & -- \\
\bottomrule
\end{tabular*}
\smallskip

\noindent C/Q denotes classical/quantum communication; $^*$ counts direct
sends apart from commit/open calls. The target is adaptive malicious
quantum-UC without erasures; unqualified UC is classical. R is the receiver.
RO/QRO/iO lists oracle or obfuscation use at the indicated layer; prog.\ means
programmable. The first two rows have $q\le n^{12}$. The Quach example is
from Section~3.2 of the full paper. Dashes mean no LWE parameter at that
layer or no comparable single-execution loss quoted, not a lower bound.
See Section~\ref{sec:related} for variants.
\end{minipage}
\end{center}

\paragraph{One execution across transfers.}
Wu and Peng~\cite{WuPeng} obtain $K=8$ for classical security with the same
delayed interface, local votes, threshold masks and authenticated assignments.
Here the real CRS is uniform. A private simulation matrix encrypts one column
per Boolean variable, even for repeated occurrences. The statistical
comparisons retain the exterior quantum state at each matching history.
Two signed matrix changes and one monitor across all transfers give $K=4$
without fresh executions or amplification. The stated CRS suffices in the
standard model (0-QROM, 0-iO).

\section{Execution model and quantum comparisons}\label{sec:model}

The two messages fix what the network sees. To specify what a later
corruption reveals, we also need the order of acceptance, readiness and
delivery. The adversary and environment are interacting quantum
polynomial-time (QPT) machines; only their ports to the honest system are
classical.

\subsection{Ports, sessions and corruption}\label{sec:ports}

The protocol being emulated is one service for all names
$\mu=(\mathsf{sid},\mathsf{ssid},S,R,\ell)$ with distinct identities and positive
public length $\ell$. The encoding is $1^{|w|}0w$ for each binary identifier
and $1^\ell0$ for the length. Fields whose sizes follow from the name and
parameters have fixed width. Distinct tags identify requests and replies.
The parser rejects illegal values and suffixes. Every packet binds source,
destination and name. Each role is used at most once per name.

\begin{itemize}
\item At a private classical input the receiver obtains $b\in\{0,1\}$ or the
sender obtains $x_0,x_1\in\{0,1\}^{\ell}$. A receiver sends upon input. A sender
can store a valid request before input and sends as soon as both are present.
Each send is atomic with the action enabling it. The sender gets no OT output.
\item The network sees the packets, names, identities, lengths and public action
order. It schedules delivery, including delay, drop and reordering. A packet from
a still honest source must be authentic. Once a source is corrupt its pending
packet can be replaced before acceptance. Each role accepts at most the first
valid incoming packet. Its log includes even the traffic it ignores: replies
before choice, malformed packets, repeated inputs and out-of-order actions.
There is no acknowledgement of private output beyond the public scheduling
interface.
\item The corruption schedule consists of classical commands at arbitrary
activation boundaries. Corrupting an identity transfers permanent control of all
its roles, with all inputs, outputs, histories, random tapes used so far and work
state. Activation indices allow the private and public histories to be merged. The
same schedule is relayed in the ideal execution. There are no local erasures.
Fair tapes are generated on demand. If unused suffixes are represented they are
independent. Local runtime and tape consumption are private.
\item The honest input, output, setup, network and control ports have classical
types. On a purported quantum submission to such a port, the channel measures the
entire classical encoding in the computational basis before processing. This
applies also to malformed packets. This is a channel convention, with identical
treatment in both worlds. All classical data that reach an honest party are
retained. There is no coherent query access to an honest party or to its
randomness. An adversary may purify its own actions. Its links with the
environment can carry arbitrary quantum states.
\item A single hybrid setup service samples once, independently of all machines,
advice, names and party randomness. It returns the same public string on every
read. There is no private setup output to any real participant and no setup
corruption. The ideal simulator supplies the entire public setup interface,
including any observation of the string through the network. There is no
additional outside read of a fixed global setup. Simulated setup is drawn before
serving requests and does not depend on them.
\end{itemize}

Dummy parties handle the ideal private interfaces. Public scheduling metadata
can be mirrored in both worlds. In particular the simulator can account for
receipt of ignored network traffic. The ideal private input logs, including any
ignored private inputs, are available for the corresponding state disclosure. A
notification and the action it enables can be processed without an intervening
scheduling opportunity.

\subsection{Delayed string OT}\label{sec:service}

Under the delayed convention of Wu and Peng~\cite{WuPeng}, a \emph{pass} fixes the
accepted bit, \emph{readiness} records that the sender can reply, and
\emph{release} delivers an output. The following rules apply separately to each
name in a single service.

\begin{enumerate}
\item The service privately stores an honest receiver's first choice and
notifies the simulator of the request name. It privately stores an honest
sender's first pair. The simulator may pass a request to an honest sender once.
The pass uses the stored choice if the receiver is then honest, or a bit
supplied by the simulator if the receiver is then corrupt.
The passed bit $c$ is immutable. Before this pass, a newly corrupt receiver can
still replace the request.
\item As soon as a pass and the honest sender pair coexist, the service records
readiness and notifies the simulator. The simulator gets the original $x_c$
if the receiver is corrupt, or when it subsequently becomes corrupt,
\textbf{even before delivery}. This record survives later sender corruption.
Readiness alone gives no output to an honest receiver.
\item Release to an honest receiver with a choice delivers once, privately.
With an honest sender it requires readiness and delivers $x_b$. With a corrupt
sender the simulator may supply any pair $(y_0,y_1)$ at delivery, even in place
of a pending honest reply. The receiver gets $y_b$. A past output is immutable.
\item Corruption gives the simulator that identity's private inputs, actions and
outputs plus the entitlement in rule 2 for a receiver. No choice is given to a
sender alone and no unselected original string is given to a receiver alone. Once
both roles are corrupt no further honest output is due. The simulator shows its
internal adversary just the corresponding real-party disclosure.
\end{enumerate}

Rule 2 resolves the timing problem in the opening example. A corrupt receiver
can decode a reply still in transit; an honest one has no output to record
until release. Appendix~\ref{sec:scope} examines the distinction.

\subsection{Quantifiers and a comparison lemma}\label{sec:instruments}

For each QPT adversary $\mathcal A$ there is one QPT simulator
$\mathcal S^{\mathcal A}$, independent of the environment, its clock and its initial state.
For every polynomially clocked quantum environment $\mathcal Z$ we allow an arbitrary
polynomial-size joint initial state on the exterior machines and a possible
reference, independent of the challenge and setup. Any efficient processing
of the final environment and reference registers is part of $\mathcal Z$.
A missing decision at the clock counts as zero. The computation can use classical
control, intermediate measurements and arbitrarily interleaved transfers. We
prove~\eqref{eq:main} for this whole system directly. In particular we require no
computational lifting theorem for classical UC.

Interactive QPT for the service, honest parties and simulator means that
through every prefix their cumulative work is polynomial in the security
parameter, cumulative permitted input length and number of activations.
This includes empty activations, malformed traffic and the work of producing
disclosures. For each fixed exterior pair we take public polynomial clocks
bounding its total work, activations and traffic, including scheduling by
$\mathcal Z$, auxiliary register sizes and the final decision. These budgets
bound the workload, not the number of sessions accepted by the service.
Section~\ref{sec:resources} converts them into a bound for the tests only.

Matching the messages alone would say nothing about the quantum memory
retained by $\mathcal A,\mathcal Z$ and their reference. Between interactions with
the classical system, their joint behavior is a quantum instrument, a family of
completely positive trace-nonincreasing maps whose sum preserves trace, indexed
by the next classical action. The instrument can include arbitrary quantum
traffic between them. For an input $\sum_{i,j}|i\rangle\langle j|\otimes X_{ij}$
at a classical port the result is $\sum_i |i\rangle\langle i|\otimes X_{ii}$.
Thus the branch includes the residual reference operator $X_{ii}$, even when it
depends on the action. A classical history can include hidden coins, private
inputs as measured, outputs and all port labels.

Matching histories carry a common subnormalized exterior operator $X$. Its trace
is the mass still shared on that history, not a conditional probability. If two
classical transitions at that history have laws $p,q$ on aligned successor
records, put $\min(p_i,q_i)X$ on each matching branch. The lost common trace is
$\operatorname{tr}(X)\operatorname{TV}(p,q)$. A common exterior instrument maps
matching operators to matching operators with the same total trace. The same
argument works with a coupling of differently encoded records that give identical
messages and the indicated related future states. Induction leaves a common
positive part of mass at least one minus the sum of lost masses. Every final
decision gap, and in fact trace distance for such statistical comparisons, is at
most that sum. Stopping on an event costs at most its hitting probability under
the comparison law plus losses already charged. This is an analysis of two
marginals. No machine constructs two copies of $X$.

We use half the trace norm of the difference for trace distance and half
the $\ell_1$ norm of the difference for total variation, also for classical
sublaws of equal mass as in~\eqref{eq:slots}, without renormalizing them.

In particular a hidden classical random variable that influences the exterior
only through a public value can be integrated or sampled conditionally on that
value, provided its other uses are kept consistent. We will verify this
explicitly for the tree, flags and late marks. For computational steps the test
simply \emph{runs} the exterior once, delivering the specified measured
interfaces. It never computes an exterior density matrix, conditions on an
unobserved measurement or inspects a private adversary register.

\section{Parameters, assumption and estimates}\label{sec:parameters}

The modulus must leave room for noisy decoding. But public evaluation
allocates a full array of residues, so its cost grows with the modulus
itself, not just the bit length. We give the size estimate first and then
bound the errors in sampling and in replacing hidden columns.

Let $\lambda$ be the security parameter. Write $\operatorname{up}(x)$ for the
least power of two at least $x$. All logarithms are binary except for $\ln$.
Our parameters are
\begin{equation}\label{eq:parameters}
\begin{aligned}
n&=\operatorname{up}(\max(\lambda,2^{24})), &j&=\log n,\\
k&=8j+6\lceil\log j\rceil+66, &q&=2^k,\\
D&=nk, &M&=(n+1)k,\\
m&=\operatorname{up}(32M), &N&=\operatorname{up}(1024D),\\
t&=n^2, &W&=4mt,\\
R_*&=3DM, &B&=\operatorname{up}(16m(R_*+1)),\\
C&=[-B,B-1]^m\cap\mathbb Z^m,
&\Omega&=[-B-R_*-1,B+R_*]^m\cap\mathbb Z^m,\\
\epsilon&=2^{-4D}, &f&=\log(2N).
\end{aligned}
\end{equation}
\paragraph{Plain decisional LWE.}
An ordinary LWE instance~\cite{Regev} has $r$ independent uniform rows
$a_i\in\mathbb Z_q^n$. The right sides are either $\langle a_i,s\rangle+e_i\bmod
q$ for one uniform $s\in\mathbb Z_q^n$ and independent integer errors with
probability mass proportional to $\exp(-z^2/n^2)$, or independent uniform residues. Advantage is
the absolute difference of acceptance probabilities. Assume negligible advantage
for QPT tests at polynomial row counts, with the same setup-independent quantum
auxiliary input convention as the theorem. For arbitrary advice states this is
the quantum-advice version of the hardness assumption. For efficiently prepared
auxiliary states their preparation can be included in the test. The sample
distribution is ordinary unstructured LWE in both cases. There is no oracle,
secret-dependent advice, related-secret assumption, modulus switching assumption
or hardness claim derived from a different parameter range.

Arithmetic on public columns is modulo $q$. The canonical little-endian
expansion $[z]$ has length $M$ for an $(n+1)$-column. Write $G$ for the block diagonal
gadget with row blocks $(1,2,\ldots,2^{k-1})$, so $G[z]=z$. Put $g=(q/2)e_{n+1}$,
write $|u|_q$ for distance to zero on the residue circle, and let $H(u)$ be the
indicator of $[q/2,q)$ on canonical residues.

For $24\le j\le32$ one has $6\lceil\log j\rceil+66=96\le4j$. For $j\ge33$, $\log
j+1\le j/4-1$ by the value and derivative at 33 and thereafter. Hence $k\le12j$
and $2^{66}n^8 j^6\le q<2^{72}n^8j^6$. Also $m\le65D$, $N\le2048D$,
$R_*+1\le4D^2$ and $B\le32m(R_*+1)$. Thus
\begin{equation}\label{eq:sizes}
  2NmWB\le 2\cdot2048\cdot4\cdot32\cdot65^3\cdot4\,D^6 n^2
  <2^{41}D^6n^2<q/8,
\end{equation}
using $8\cdot 2^{41}12^6<2^{66}$. In particular $mt,mBt,mtR_*,16Dt<q/8$. All
widths and depths below are polynomial. The large cutoff simplifies the
inequalities.

\paragraph{Finite sampling.}
All real draws use fair bits at fixed widths along the realized path.
Auxiliary sampling may also require a uniform integer from a set of size
$a>1$. Each attempt draws $\lceil\log a\rceil$ bits, accepting a result below
$a$. The sampler makes at most $4D$ attempts and returns the unique element
deterministically for a singleton. The probability of exhaustion is at most
$\epsilon$, including when conditioning uniformly on a specified interval of
tapes. For dyadic probabilities the sampler compares a fixed-width integer
tape to the numerator. A failed auxiliary draw permits a fixed default and
entry into a failure state. We first compare the uncapped laws and then
account for every failure.

For locally generated genuine matrices the implemented errors have support
$[-t,t]$. Let $p=32D$, $u=\exp(-1/n^2)$. The sampler approximates $u$ from
below by summing its alternating Taylor series through odd degree $p+1$ and
flooring to $p$ binary places. The resulting $u'$ lies in $[0,1]$ with error
at most $2^{1-p}$, by the next term. Starting with weight 1 and ratio $u'$,
each step multiplies the weight by the old ratio and the ratio by the
floored square of $u'$, flooring products to $p$ binary places. The exact
values at index $i$ would be $u^{i^2}$ and $u^{2i+1}$. A product of two numbers
in $[0,1]$ accumulates at most the sum of their absolute errors plus $2^{-p}$ for
flooring. The ratio error after $i$ updates is at most $(2+6i)2^{-p}$ and each
weight error through $t$ is at most $10(t+1)^2 2^{-p}$. The sampler reflects
the weights at zero, normalizes by the exact sum of these dyadics, floors
cumulative endpoints in increasing order to $p$ places and samples with $p$ bits.

The two omitted tails have total probability at most
$2e^{-n^2}\sum_{i\ge1}e^{-2i}<e^{-n^2}$ using the weight at zero. Normalization
costs at most twice the sum of weight errors by adding and subtracting the law
with the original denominator. Rounding costs at most $(2t+1)2^{-p}$. The total
is at most $\epsilon$ since $n^2\ge32D$ and $t\le D^2$. In particular a true
error exceeds the support with probability at most $\epsilon$. A \textbf{genuine
matrix} has $m$ independent columns $(a,\langle a,s\rangle+e)$ with one uniform
secret and these implemented errors. Imported true challenge columns are charged
separately.

\paragraph{Uniform images.}
For a fixed matrix $U\in\mathbb Z_q^{a\times d}$ let $\delta_U$ be the variation
distance of $Ur$ from uniform for uniform binary $r$. For a uniform matrix,
\begin{equation}\label{eq:image}
  \mathbb E_U\delta_U\le \tfrac12\sqrt{2^{ak-d}}.
\end{equation}
Indeed two distinct binary vectors differ in a unit coordinate, so the
probability their images coincide is $q^{-a}$. The expected sum of squared
deviations of the image masses from $q^{-a}$ is at most $2^{-d}$. The bound
follows by Cauchy--Schwarz over images and again over matrices. For a product of even-length
integer intervals, first condition on the adjacent pair in each coordinate. Its
independent low bit gives a translated binary image. Convexity gives the same
fixed-matrix~bound. Signs~and~translations preserve it. The expectation
in~\eqref{eq:image} is below $\epsilon$ for $(a,d)=(n+1,m)$ or $(n,16D)$.

A later decision can bias the conditional law of the matrix. We therefore
hold the initial uniform matrix fixed, sum the fixed-matrix estimates for
fresh translated draws up to a deterministic clock bound, and only then
average over the matrix.

\paragraph{Concentration.}
For independent $[0,1]$ variables and a sum of $r$ of them, either one-sided
deviation by $h\ge0$ from its mean has probability at most $\exp(-2h^2/r)$. For a
single variable the second derivative of the log moment generating function is a
tilted variance, at most $1/4$ since the squared deviation from $1/2$ is at most
$1/4$. Integrating twice gives a centered log bound $u^2/8$. Independence
lets us multiply these bounds; the exponential tail is optimized at $|u|=4h/r$.

\section{Authenticating the name and local columns}\label{sec:authentication}

After corruption a receiver may alter a pending request. The simulator
needs to distinguish a change to the core of local columns from a
change confined to other fields. It privately certifies the name and core
together. A certificate for a fresh pair will matter only at the first
failure of extraction.

A uniform $L\in\mathbb Z_q^{n\times16D}$ defines $h(X)$ as the $D$ bits of $LX$
for $16D$-bit $X$. For any binary string $w$ left-pad $w\,1\,0^{|w|}$ minimally
with zeros to a multiple of $15D$. Starting at $0^D$, replace the state with $h$
of the state followed by the next $15D$ bits. Call the final state $h^*(w)$. This
encoding is suffix-free. The trailing run fixes the original length and therefore
the entire padded length. Given equal digests for distinct strings, compare the
last compression inputs backwards while they agree. Agreement gives equal
preceding states and equal last blocks. Suffix-freeness ensures that before
either stream ends we reach distinct inputs with equal image.

\subsection{\texorpdfstring{T\kern0.04em r}{Tr}ee and certificate}\label{sec:tree}

Bit prefixes index the vertices of a depth-$D$ binary tree. At an
internal prefix $a$, a bank $Y_a$ has $4D$ entries indexed by child
$i\in\{0,1\}$, bit number $r\in[D]$ and value $c\in\{0,1\}$. In the private
procedure each is $h(X_{a,i,r,c})$ for a new independent uniform $16D$-bit
opening. Only the root bank is public at setup. The procedure generates all
other banks lazily by prefix, even on equal public values. The label of an internal child is $h^*$ of
its ordered bank, and a leaf label is $0^D$.

For $w=\operatorname{encode}(\mu,\mathsf{core})$, the bits of $h^*(w)$ select a path. A
certificate consists of the internal banks below the root on this path and, for
each edge $i$ to a child of label $d$, the $D$ openings $X_{a,i,r,d_r}$. The
verifier computes the labels and compares the required opening hashes with
the corresponding parent entries. The private procedure reuses the same
child on a previously traversed edge and retains the traversals and the first
string for each used digest. The certificate length depends only on $n$. Only the digest of the
possibly long $w$ enters the circuit. All lists use increasing index order.

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}esh certificate lemma}\label{sec:certificate}

Suppose a valid certificate is presented for a string different from every string
previously certified by the private procedure. We compare it with the private
tree up to the first disagreement, without inspecting any unused opening.

\begin{itemize}
\item If its digest was already used, comparison with the retained string gives
distinct compression inputs with the same image.
\item Otherwise we trace its path from the root. On a used edge with a different
proposed child bank, equal labels give such a compression equality. Unequal
labels require a position that was never opened, at their first differing bit. On
the first unused edge we select the first required position. If all preceding banks
agreed, this edge must exist because the digest is new.
\item Only now do we compare the supplied opening at the selected position
with the stored one. A difference gives distinct compression inputs of equal
image. Equality guesses the exact stored opening.
\end{itemize}

The comparison up to selection does not inspect unused openings. For each
allocation, up to first intended use of that opening, all exterior actions and
internal computations affecting selection depend on it only through $y=h(X)$.
This includes computation of child labels, encrypted certificates, later state
disclosures and the test of whether to stop. Fix the matrix and all independent
data at allocation. For each $y$ the resulting process, including arbitrary
quantum instruments, induces a subdistribution $p_y(x)$ of \textbf{classical}
guesses for this position, with total mass at most one. Treat first use, another
selection or termination as no guess. The success mass is at most
\begin{equation}\label{eq:guess}
  2^{-16D}\sum_y \sum_{x:h(x)=y}p_y(x)\ \le\ 2^{-15D}.
\end{equation}
This bound holds conditional on the allocation prefix, since the new opening is
independent of the exterior at that prefix. Summing over allocated positions
affects only this guess bound, not the probability of obtaining the compression equality. We use the
lemma once at a stopping time and charge~\eqref{eq:guess} only as a statistical
term.

\section{Checking an assignment by public column operations}\label{sec:evaluation}

The sender never receives a certificate in the clear. It must compute
from the request alone a column for each check, even if the receiver
substitutes arbitrary wire values. The same variable must have the same
meaning wherever it occurs.

\subsection{Boolean computation}\label{sec:circuit}

The certificate verifier takes a public digest, $L$ and root bank, and a private
certificate. We compile it into a fixed fan-in-two Boolean circuit over AND,
XOR and NOT. Conditional selection uses XOR and AND, and equality uses negated
XOR followed by AND. For each matrix hash the circuit conditionally adds the
columns in order to zero-initialized $k$-bit accumulators with ripple carries,
dropping the last carry. Digest bits and computed labels select the bank
entries for all required comparisons. Bounds, padding lengths and array
addresses are fixed for a given $n$. Explicit input wires for public values
make the gate list independent of them. This specifies a uniform polynomial
construction. Any one fixed expansion and ordering of these elementary operations
is used by both parties.

Each input and gate output has \textbf{one} variable. A predicate checks each
gate on its arguments and result. Unary predicates fix the public and constant
inputs and require acceptance. Denote the predicates by $P_1,\ldots,P_J$, of
arity at most three, and the number of variables by $V$. The request contains
one column $U_h$ per variable $h$, shared by all predicates that read it.
Real tapes contain no openings of wire encryption coins.

The simulator generates a private genuine matrix $E$ with secret $v$ at setup,
independently of the genuine matrix $A$ with secret $s$ used below. Write $\beta$
for the $D$ bits of $v$. In a simulated assignment the encryption of bit $c$ is
$Er+cg$ with fresh uniform binary $r\in\{0,1\}^m$. A column $U$ decodes to the
indicator that $\langle(-v,1),U\rangle\bmod q$ lies in $[q/4,3q/4)$. An encrypted
bit decodes correctly because $mt<q/8$.

For any packet, including arbitrary substituted columns, let $a_p$ be one if
predicate $P_p$ fails on the decoded variables, zero otherwise. If every $a_p=0$,
decoding each variable once yields a valid certificate. This follows from the
public-input checks and induction through the gates. It does not require any
encryption witness. This single-valued decoding is why occurrence shares are
unnecessary here.

\subsection{Evaluating a predicate}\label{sec:root}

Each $a_p$ is a public layered branching program with secret selector bits
$\beta$. To decode $U=(u,z)$ the program starts at residue $z$ and for each bit $\beta_{i,b}$
adds $-2^b u_i$ when it is one. It visits all $D$ bits in order even on zero
coefficients. The final transition tests the interval, saves the resulting bit
and initializes the next scan. At most three scans store at most three bits
besides the residue. The leaves compute the indicated failure from these bits.
Depth is at most $3D$, width at most $8q$ up to constant terminal states. Public
transitions depend only on the packet and public values. The program allocates
the full residue arrays.

To let the sender evaluate this program without the selector bits, the
simulator samples independent uniform binary $m\times M$ matrices $J_i$
at setup and publishes
\begin{equation}\label{eq:public}
  Q_i=A J_i+\beta_i G\quad (1\le i\le D).
\end{equation}
For any setup the public algorithm gives a leaf of bit $c$ the value $cg$. From
the two child values $z_0,z_1$ at a node reading bit $i$, compute
\begin{equation}\label{eq:node}
  z=z_0+Q_i[z_1-z_0]\pmod q.
\end{equation}
The algorithm evaluates each node once in reverse order. Write $T_p$ for the root.
Under~\eqref{eq:public}, the value is exactly the selected child plus $A
J_i[z_1-z_0]$. Summing on the single selected path gives
\begin{equation}\label{eq:lift}
  T_p=a_p g+A R_p,\qquad
  R_p=\sum_{\text{selected nodes}}J_i[z_1-z_0],\qquad
  \|R_p\|_\infty\le3DM=R_*.
\end{equation}
The sum defining $R_p$ uses ordinary integer lifts. Each summand has coordinates
at most $M$. Knowing $\beta,J_i$ suffices to compute it with no secret of $A$.
Formula~\eqref{eq:lift} is valid also for uniform $A$ and for arbitrary packet
columns.

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}ee and restricted columns}\label{sec:free}

Let $\nu=(-s,1)$ and let $\xi$ be the supported error lift of $A^T\nu$. Call a
column $u$ \textbf{free} if $|\nu^T u|_q>q/8$ and \textbf{restricted} otherwise.
Any $Ar$ with $r\in C$ is restricted by~\eqref{eq:sizes}. An independent uniform
column is restricted with probability $1/4+1/q$ because the last coordinate of
$\nu$ is one.

If $a_p=1$ then $|\nu^TT_p|_q\ge q/2-mtR_*>3q/8$. Two restricted columns cannot
sum to this root by the triangle inequality on the circle. If every predicate
passes, all roots have the bounded preimages in~\eqref{eq:lift}. These two
implications will respectively permit extraction from new requests and
explanation of simulated honest requests. The real parties perform neither secret
test.

\section{Masks and permutations of sender tapes}\label{sec:masks}

An explanation of a reply has to survive disclosure of the sender's coins.
It is not enough to hide a vote from the receiver. We need to reverse a
mask while preserving both the public record and the law of the entire
tape. A free column allows this change locally.

\subsection{Protection at one column}\label{sec:protection}

At a public column $u$ the sender draws independent uniform $z\in\mathbb Z_q^{n+1}$,
$w\in\{0,\ldots,W-1\}^m$ and $d\in\mathbb Z_q$. The public record and the private
bit are
\[
  (A^Tz+w,d),\qquad H(u^Tz+d).
\]
A pad is the XOR of $N$ such independent bits. An encoding sends the $N$ records
and the XOR of the protected bit with that pad. Protection uses $N$ independent
encodings of that same bit. The decoder with $u=Ar$, $r\in C$, uses $r^T(A^Tz+w)$
in place of $u^Tz$ in each record and takes majority of the decoded encodings.
Every majority tie gives zero.

The difference has a lift bounded by $mBW$. For a shift of this size at most
$2mBW$ of the $q$ dithers change the half-circle bit. The union bound for an
encoding is $2NmBW/q<1/8$. The majority error is at most
$\exp(-2(3/8)^2N)\le\epsilon$ for any fixed key, preimage and bit. This is
independent of the mode of $A$.

For genuine $A$ and free $u$ we need a permutation of the \textbf{original fair
coins} that preserves the public records and reverses a pad. We give an
involution, with a small invariant failure set.

\begin{enumerate}
\item If $\xi\ne0$, the $w$ box splits into chains in steps of $-\xi$. We pair
consecutive points starting at the first point on each chain, leaving the last
alone on odd chains. The interval of integer steps that keep a given point in the
box is found by intersecting coordinate inequalities, so finding its partner is
efficient. Points without a predecessor number at most $\|\xi\|_1 W^{m-1}$ by a
union bound over boundary strips. The unpaired fraction is at most $mt/W=1/4$.
The forward move adds $\nu$ to $z$ and the backward move subtracts it. This
keeps $A^Tz+w$ fixed.
\item If $\xi=0$, the map fixes $w$ and shifts $z$ by $+\nu$ at an even last
coordinate and $-\nu$ at an odd one. Since $q$ is even and $\nu$ ends in one,
this is a pairing.
\item In either case a pair qualifies only if its two bits at the given $d$ differ.
This symmetric test succeeds for a fraction $2|\nu^Tu|_q/q>1/4$ of dithers on a
pair. Thus a repetition is eligible with probability at least $3/16$. Swapping
the first eligible repetition of a pad leaves its index first and eligible.
The probability that no repetition qualifies is at most
$(13/16)^N\le\epsilon$.
\end{enumerate}

Changing a protected bit requires a pad swap in \textbf{every} encoding. On joint
success the transmitted encodings stay identical after changing the bit. Absence
anywhere is an invariant condition. All record coins have power-of-two ranges, so
the permutations are also permutations of bit tapes.

\subsection{Threshold mask at a list of columns}\label{sec:threshold}

For a list, we need to change the mask without changing any share at a
restricted column. We work in $\mathbb F_{2^f}$ with the polynomial basis
starting with $1$, and let $\pi$ read its constant coordinate. The public
convention fixes the first monic irreducible of degree $f$ in binary order
and the first $N$ distinct nonzero element labels $\alpha_i$.
Trial division is polynomial since $2^f=2N$. For existence, in a splitting field
the $2^f$ distinct roots of $X^{2^f}-X$ form a field by the Frobenius identity.
The orbit of any root under squaring has length dividing $f$, and its orbit
polynomial has coefficients fixed by squaring, hence binary. A binary polynomial
vanishing at the root vanishes on the orbit, so this orbit length is its degree.
Proper shorter orbits together account for at most $\sum_{i=1}^{\lfloor
f/2\rfloor}2^i<2^f$ roots.

Polynomial sharing~\cite{Shamir} supplies the mask. For a list of $N$ columns
the sender draws independent uniform field coefficients for a polynomial $P$
of degree at most $N/2$, including its constant term. Its mask is $\pi(P(0))$.
At column $i$ the sender protects the $f$ bits of $P(\alpha_i)$ separately.
Given more than $N/2$ marked preimages, the receiver decodes the first
$N/2+1$ marked shares in index order and interpolates at zero. With fewer
than the required number it returns zero. The selected
shares always specify a unique polynomial, even under a malformed but correctly
shaped reply. The Lagrange polynomials $\prod_{j\ne
i}(X-\alpha_j)/(\alpha_i-\alpha_j)$ on the selected points give the formula, and
uniqueness follows from the root bound.

Suppose the restricted index set $I$ has size at most $N/2$. We add to $P$ the
polynomial
\begin{equation}\label{eq:translate}
  L_I(X)=\prod_{i\in I}(1-X/\alpha_i).
\end{equation}
Its degree fits, it vanishes on $I$, and $L_I(0)=1$ flips the mask. The changed
share bits are determined by $I$ alone and occur only at free columns. Each
encoding of each changed bit needs a corresponding pad swap. If any swap is
unavailable, the map fixes the entire coefficient and pad block and records
failure. Otherwise it translates the coefficients and performs all swaps. Characteristic two,
the fixed differences and invariant eligibility make the whole map an involution.
It preserves the public protections and flips the mask on success. For an
individual local mask the same rule uses a single uniform bit at a free
column.

Consequently any desired change of a vote XORed into a masked public bit can be
matched by a change of one such mask. The vote and that mask then change
together. The desired change and choice of mask must be independent of the fresh
mask and protection coins conditional on keys and other data. For each fixed
choice the whole map, including its identity on failure, preserves the uniform
tape law. We never justify uniformity by conditioning on successful swaps.

\section{The two-round protocol}\label{sec:real}

Only the receiver marks columns. Its first message gives the sender the
columns and a public check on their sums, but no list of marks. The sender
therefore protects votes on both sides in its single reply.

\paragraph{Setup.}
The setup service draws independent uniform bits once and parses the
following fields at their exact widths.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Field} & \textbf{Shape} \\
\midrule
$A$ & $(n+1)\times m$ residues \\
$(Q_i)_{i=1}^D$ & $D$ matrices of $(n+1)\times M$ residues \\
$L$ & $n\times16D$ residues \\
$Y_{\varnothing}$ & $4D$ strings of $D$ bits \\
\bottomrule
\end{tabular}
\end{center}

The CRS has $Mm+DM^2+20D^2$ bits. The field representation and the verifier gate
list are deterministic public computations of $n$. Neither consumes setup
randomness. In particular there is no public matrix $E$, private setup channel,
or per-name setup.

\paragraph{First message, receiver to sender.}
There are $N$ vertices for each side $a=0,1$ and each bit position $h\in[\ell]$.
Each vertex has $N$ local columns. On side $b$ the receiver marks a vertex
exactly when its fresh two-bit tape is 00. At a marked vertex the receiver
forms all columns as $Ar$ with independent uniform $r\in C$ and retains the
preimages. Each coordinate is a uniform $\log(2B)$-bit integer offset by $-B$.
At \textbf{all} other vertices, including the opposite side, the columns are
independent uniform literal tapes. This array in order of side, bit, vertex
and column is the core. Marks are private.

The receiver computes the digest of the name and core, draws all $V$ wire
columns as independent uniform literal tapes and evaluates~\eqref{eq:node}
for every predicate. For each $p$ and each slot $i\in[N]$ it marks side $b$
when a fresh two-bit integer is less than three. A mark calls for a fresh
uniform $r\in C$ and $t_{p,i,b}=Ar$. Otherwise $t_{p,i,b}$ is a uniform literal
tape. The remaining column is determined by
\begin{equation}\label{eq:master}
  t_{p,i,0}+t_{p,i,1}=T_p.
\end{equation}
Call these the master columns. The request contains the tagged name, core, wire
columns and all ordered pairs in predicate and slot order. A sender checks
canonical shape and name and recomputes the digest, roots and \textbf{every}
equation~\eqref{eq:master} on the actual packet. No preimage or certificate is
requested.

\paragraph{Second message, sender to receiver.}
At readiness the sender uses fresh, disjoint coins for every vertex $j'$ on
side $a$ at position $h$.

\begin{itemize}
\item A vote $P_{j'}$ agrees with $x_a[h]$ exactly when a three-bit integer
is below five.
\item The sender draws a fair bit for each local column and protects it there
as in Section~\ref{sec:masks}. For each predicate $p$ the sender draws a fresh
threshold polynomial and sends its protected shares at the $N$ master columns
for $(p,a)$. The same master columns serve different vertices, each with
fresh polynomials and protection coins.
\item The sender transmits $Z_{j'}$, the XOR of the vote, all its local masks
and all its polynomial masks.
\end{itemize}

The reply consists of the tagged name and the ordered protections and $Z$ values.
Indices increase within each family: local before master, then predicate,
slot, share bit, encoding and repetition as applicable. The sender draws
record coins in the order $z,w,d$ and sends only $(A^Tz+w,d)$ for that record. A role
consumes all its draws in algorithm order, following its actual branches. All
other work is deterministic given the tapes, inputs and packet history.

Let $U_{\mathrm{bits}}=2\ell N(N+JNf)$ be the count of protected
bits in one reply. Excluding tags and names, the two packet sizes in bits are
\[
  M(2\ell N^2+V+2JN)
  \qquad\text{and}\qquad
  2\ell N + U_{\mathrm{bits}}N\bigl(1+N(m+1)k\bigr).
\]
The parser uses these counts before allocating or evaluating data-dependent work.
The unary length in the name keeps these sizes polynomial in the input length and
security parameter.

\paragraph{Output.}
On a correctly shaped reply the receiver recovers the masks at each marked
vertex on side $b$ from the local and marked master preimages by the
interpolation rule of Section~\ref{sec:masks}. It removes the masks from
$Z_{j'}$ by XOR. For each bit the majority of the resulting votes determines
the output, with zero on ties including no marks. This gives a total
deterministic decoder on accepted replies. Every party retains its actual tapes
and computations, including on pending deliveries.

\paragraph{Correctness.}
For each chosen bit the chance of fewer than $N/8$ marked vertices is at most
$e^{-N/32}$. For each predicate the chance of at most $N/2$ marked slots is at
most $e^{-N/8}$. We count these failures when the receiver generates the
request, and protection errors at every required marked key when the sender
replies, conditional on preimages and bits. With at least $N/8$ marked vertices, independent true votes with
agreement $5/8$ fail to give a strict majority with probability at most
$e^{-N/256}$. This last estimate concerns the underlying votes without
conditioning on decoding success. The error bound per honest transfer is
\begin{equation}\label{eq:correctness}
  \ell(e^{-N/32}+e^{-N/256})+J e^{-N/8}+U_{\mathrm{bits}}\epsilon.
\end{equation}
Each exponential is at most $\epsilon$ by $N\ge1024D$. Counting failures when
generated covers subsequent selective delivery. The bound is uniform over the
public string.

\section{Straight-line ideal simulator}\label{sec:simulator}

The order in which inputs become known to the simulator need not match
the order of the two messages. Throughout, the simulator runs $\mathcal A$
once and forwards its quantum communication with $\mathcal Z$ unchanged.
It emulates the public classical interfaces of Section~\ref{sec:model} with
one activation log, one record per name and a single private tree.

At setup the simulator draws independent genuine $A,E$ with secrets $s,v$,
forms~\eqref{eq:public}, and generates uniform $L$ and an honestly hashed
root bank as in Section~\ref{sec:authentication}. It retains the private
information, including $(\nu,\xi)$. The public fields have exactly the shapes
of Section~\ref{sec:real}. No honest party's disclosure includes this private
setup.

On an exception below, including exhaustion of an auxiliary sampling
cap, the simulator stops simulated network progress and returns default
strings on further simulated disclosures. This changes no
service rule or past record. The comparison charges the first failure, not
each subsequent activation. Table~\ref{tab:timing} lists the disclosures
for one name.

\subsection{Honest request notification}\label{sec:notification}

The notification names the request but omits the choice. The simulator
therefore draws an independent fair flag $\kappa$ at each vertex on
\textbf{both} sides. At flag one it forms all local columns from independent
ordinary preimages in $C$ and keeps the preimages private. At flag zero it
draws the columns uniformly. Conditional on the trapdoor, a flag-zero vertex
lacks a free column with probability $(1/4+1/q)^N\le\epsilon$. We count this
event at creation for every such vertex, before any decision about the packet.

The simulator privately certifies the name and core, evaluates the Boolean
circuit on the true certificate, encrypts every variable using $E$, and
computes the public roots and the integer $R_p$ of~\eqref{eq:lift}. All
failure bits are zero. Independently for every slot of every test, the
simulator samples $r_0$ uniformly in $\Omega$ by coordinates and sets
$r_1=R_p-r_0$ and $t_{p,i,a}=Ar_a$, satisfying~\eqref{eq:master}.

On each hypothetical side $a$, the simulator marks the slot only if
$r_a\in C$ and an independent coin succeeds with probability
\begin{equation}\label{eq:gamma}
  \gamma=\frac34\frac{|\Omega|}{|C|}.
\end{equation}
This is dyadic and below one since $|\Omega|/|C|=(1+(R_*+1)/B)^m\le
e^{1/16}<4/3$. Both $\Omega$ and $R_p-\Omega$ contain $C$. Thus for either fixed
side, given $R_p$, the joint mass of a mark and each specified $r\in C$ is
$3/(4|C|)$. The marked preimage is uniform on $C$, and the mark probability is
$3/4$. Slots are independent given the roots and their lifts. The two sides of a
slot need not be independent. The simulator sends the resulting request.

A receiver state for side $a$ uses that side's master marks. Each marked
slot carries a uniform tape from 00, 01, 10 and the preimage; each unmarked
slot carries 11 and its literal column. The other column follows
from~\eqref{eq:master}. The transmitted wires are themselves the literal
tapes. Local marks, specified below, lie among the flag-one vertices on
side $a$. Each marked vertex has tape 00 and its preimages. Each unmarked
vertex on side $a$ has a uniform tape from 01, 10, 11 and literal columns.
Side $1-a$ has only literal columns. No hidden preimage of an unmarked
vertex appears in this state. Replaying Section~\ref{sec:real} on these
tapes reproduces all temporary computations and the request exactly.

\paragraph{Early local marks.}
If the receiver is corrupted before an honest response, the simulator learns
the original choice, marks each flag-one vertex on that side independently
with probability $1/2$ and fixes the state. A valid corrupt-sender delivery
with no original honest response requires both candidates, prepared this
way if necessary. A previously prepared candidate is always reused.

\subsection{Acceptance and readiness}\label{sec:pass}

Acceptance fixes the bit, even if the sender has no input yet. The simulator
emulates public validation and passes once at the first valid acceptance by
an honest sender, before processing any readiness.

\begin{itemize}
\item If the receiver is still honest the functionality makes the honest pass.
\item With a corrupt receiver, call the core \textbf{preserved} if a request was
sent while this receiver was honest under this name and its complete core is
unchanged. The simulator passes the original choice learned on corruption,
even if the wire array and all master columns have changed.
\item All other corrupt-receiver acceptances have a \textbf{new core}. The
simulator searches in a fixed order for a side $a$ and predicate $p$ with
at most $N/2$ restricted accepted slots on that side. It remembers this pair
and passes $1-a$. If no such pair exists it records $\mathsf{Bad}$ and fails.
\end{itemize}

An honest pass followed by receiver corruption before readiness uses the
preserved case and the fixed original bit. Classification for a stored request
never changes with later packets. When readiness occurs, the accepted packet is
fixed. If the receiver is corrupt the functionality now supplies the passed
string, so the simulator generates an ordinary reply on that side. It uses
independent \textbf{fair placeholder votes} $P^*$ on the other side, or
everywhere if both roles are honest at readiness. Every vertex has ordinary
independent masks and protection coins. The simulator sends the reply
immediately and saves the original placeholders and coins.

\subsection{Sender disclosure}\label{sec:sender}

Corrupting the sender reveals the original input pair if supplied. An honest
reply must now agree with that pair, whether or not anyone has received it.

\begin{itemize}
\item An ordinary vertex retains its actual reply tapes.
\item In a both-honest reply or on the opposite side of a preserved core, a
flag-one vertex retains its placeholder. At flag zero the simulator draws a
target vote agreeing with the true bit with probability $3/4$. If the vote
must change, the simulator changes the mask and protection coins at the
first free local column of that vertex as in Section~\ref{sec:masks}. The
absence of such a column in this case causes failure.
\item On the placeholder side of a new core the simulator independently draws
a target at each vertex with agreement probability $5/8$ with the true bit.
Any required change uses the remembered predicate and its threshold mask
at that vertex, as in~\eqref{eq:translate}.
\end{itemize}

At each placeholder vertex the simulator samples a three-bit vote tape
uniformly from the first five or last three integers according to final
agreement. It supplies the original or transformed mask and protection
tapes and fails if a required swap is unavailable. On success the change
in mask cancels the change in vote in $Z_{j'}$,
and all transmitted protection records are unchanged. No knowledge of the choice
is needed when only the sender is corrupt.

\begin{table}[t]
\centering
\caption{Timing of corruptions and state disclosure for one name.}\label{tab:timing}
\medskip
\small\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.26\linewidth}Y@{}}
\toprule
\textbf{Corruption time} & \textbf{Information available} & \textbf{Action by the simulator} \\
\midrule
$R$ before any honest request & No tape for an honest choice & Treat an eventual valid request as new. \\
\addlinespace
$R$ between request and pass & Original $b$ & Freeze early marks and classify the accepted core at pass. \\
\addlinespace
$R$ between pass and readiness & Original $b$ and an existing honest pass & Freeze early marks and keep the passed choice. \\
\addlinespace
$S$ before an honest reply & Inputs so far and any stored request & If $R$ stays honest, decode a later malicious reply on both early candidates. \\
\addlinespace
$R$ first after an honest reply & $b,x_b$ even without delivery & Freeze late marks, keep the original output log and give no new output on a pending reply. \\
\addlinespace
$S$ first after an honest reply & Original $x_0,x_1$ & Explain the sent packet with those inputs. For a pending replacement, decode the actual bytes using late candidates from the original votes. \\
\addlinespace
Either after release & That role's records, including any actual output & Preserve the release and reuse every previously fixed state. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Late marks, delivery and full histories}\label{sec:late}

Suppose the network still holds the reply from a both-honest exchange.
At receiver corruption the simulator learns the choice and the original
selected string, just as it would after delivery. On the chosen side it
marks each flag-one vertex independently with probability $5/8$ when the
original $P^*$ agrees with the selected bit, and $3/8$ otherwise. It never
marks flag zero. Sender disclosure leaves the flag-one votes unchanged.
If the sender was corrupted first, the original pair suffices for both
hypothetical states. Even a pending replacement does not change which
pair determines the marks.

At accepted delivery to an honest receiver, the sender's status determines
which bytes the receiver can rely on.

\begin{itemize}
\item With an honest sender the simulator requests private release without
learning a choice or string. At later reconstruction it checks the state
against the recorded output and fails on disagreement.
\item With a corrupt sender the simulator prepares both candidate receiver
states if necessary, using early marks in the absence of a prior honest
reply and late marks otherwise. It decodes the actual accepted bytes
deterministically with each state, submits the resulting pair for delivery
and retains the states. It uses the actual state on subsequent receiver
corruption. This covers the unchanged delayed
packet as well as a replacement. No such pair is exposed to the internal
adversary.
\end{itemize}

Before delivery the receiver log contains no output, even when rule 2 makes
the selected value available. A receiver corruption after an honest reply
but before delivery calls for late marks using that value immediately. A
role corrupted before it acted has only its existing inputs and history. A sender
before readiness may have just a stored packet or just an input. A receiver
corrupted before acceptance may change any request bytes under its control.
Subsequent acceptance uses those bytes. Once both roles are corrupt there is no
additional honest action on that name.

At every corruption the simulator merges the identity's roles at the recorded
indices and supplies the inputs, actual incoming and outgoing history, random
tapes and deterministic work reconstructed from them. For simultaneous corruptions either
order can be processed within one activation with both disclosures available.
Once disclosed a state is never changed. The private candidates, flags, tree and
setup secrets belong to the simulator alone. In particular the private input
logs are not available before the corresponding disclosure. Only the proof
experiments below can read honest inputs at arrival. The simulator reads no
private adversary state, rewinds neither machine and needs no exterior clock.

In Table~\ref{tab:timing}, $R$ and $S$ refer to the roles of one name.
Corruptions on other names matter only through identity-wide disclosure
and the ensuing schedule.

\Needspace{11\baselineskip}
\section{Comparing the simulation to a reference execution}\label{sec:comparison}

The simulator can wait for a corruption before fixing a tape. An honest
party cannot. We compare the two orders of sampling at the moment a vote
first matters, so a later decision to corrupt may depend on the reply.

\subsection{The reference experiment and its monitor}\label{sec:reference}

Our real-network experiment $\mathcal J$ sees honest classical inputs
\textbf{when they arrive}. This is a privilege of the proof experiments,
unavailable to the simulator of Section~\ref{sec:simulator}. Setup and honest
requests are simulated, but already at request creation the experiment thins
the local flag-one vertices independently by $1/2$ on the actual chosen
side. It keeps only the actual local and master marks and resulting receiver
tapes, together with the flags and private tree. Discarding redundant private
preimages leaves honest tapes and logs intact.

At an honest response the experiment draws the final votes independently.
The following agreement probabilities depend on the actual inputs, any
referenced honest core with its marks and flags, and the corruption status
\textbf{at response}.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}Yr@{}}
\toprule
\textbf{Case} & \textbf{Agreement} \\
\midrule
Both honest, chosen side, marked & $5/8$ \\
Both honest, chosen side, unmarked with flag one & $3/8$ \\
Both honest, chosen side, flag zero & $3/4$ \\
Both honest or preserved with corrupt receiver, opposite side, flag one & $1/2$ \\
Both honest or preserved with corrupt receiver, opposite side, flag zero & $3/4$ \\
Preserved with corrupt receiver, chosen side & $5/8$ \\
New core, either side & $5/8$ \\
\bottomrule
\end{tabularx}
\end{center}

Each vote gets a uniform conditional three-bit tape. The real algorithm
supplies the final mask and protection tapes and decodes incoming bytes.
Corruption reveals actual histories. There is \emph{no test of freeness or
extraction at acceptance} in $\mathcal J$ itself, so it can run without $s$.

\paragraph{\texorpdfstring{T\kern0.04em w}{Tw}o monitor laws.}
For an experiment $X$, write $X^{\mathrm{cap}}$ for the finite implementation
of Section~\ref{sec:parameters}, with auxiliary rejection sampling truncated at
$4D$ attempts per draw. Write $X^\infty$ for the untruncated comparison law.
An unqualified executable experiment uses the cap. Only the attempt limit
changes: the implemented error sampler, the exterior clock and the true
challenge distributions stay fixed. To monitor $\mathcal J$, sample $A$
locally with known secret $s$ and stop at the first $\mathsf{Bad}$ acceptance
of Section~\ref{sec:pass} over all names. Until stopping, the monitor does not
affect the view. Define
\[
  p_{\mathrm{bad}}^{\mathrm{cap}}=\Pr_{\mathcal J^{\mathrm{cap}}}[\mathsf{Bad}\text{ is reached}],
  \qquad p_{\mathrm{bad}}^\infty=\Pr_{\mathcal J^\infty}[\mathsf{Bad}\text{ is reached}].
\]
Couple the draws up to the first call that would require more than $4D$ attempts.
Each call exceeds this limit with probability at most $\epsilon$ conditional on
its prefix. There are at most $T$ calls before stopping, with $T$ as in
Section~\ref{sec:resources}. Thus
\[
  \big|p_{\mathrm{bad}}^{\mathrm{cap}}-p_{\mathrm{bad}}^\infty\big|\le T\epsilon.
\]
The next two subsections use the uncapped laws. The executable monitor in
Section~\ref{sec:tests} uses only the capped law.

\Needspace{10\baselineskip}
\subsection{The vote law with adaptive inputs}\label{sec:votes}

If the receiver is corrupted first, its late marks depend on votes the
sender may later have to explain. For a chosen flag-one vertex after a
both-honest response, fix the original selected bit. The fair placeholder
and late rule give the following joint masses.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcc@{}}
\toprule
 & \textbf{Placeholder agrees} & \textbf{Placeholder disagrees} \\
\midrule
Mark & $5/16$ & $3/16$ \\
No mark & $3/16$ & $5/16$ \\
\bottomrule
\end{tabular}
\end{center}

The row sums are $1/2$ each for \textbf{every} input. Thus one can first draw the
mark with probability $1/2$ and then use agreement $5/8$ or $3/8$ according to
that mark. This is equality of joint masses including the vote. Merely matching a
marginal distribution of the output would not suffice.

To see that this order change is valid, fix the simulated request generation data
before thinning, including flag-one preimages and master data. Before its first
use a thinning coin does not affect the request, acceptance with honest receiver,
exterior scheduling or any other name. In particular in $\mathcal J$ all pre-use
branches differing only in that coin have the same exterior operator up to their
classical weights. The first use can be early corruption or a corrupt-sender
decoding before an honest response. Both give the early law. Otherwise at
response, for each possible measured sender input multiply the same exterior
operator by the four table masses. The input itself can have been selected by an
instrument depending on the entire preceding public history. The equality holds
separately for each such branch. Conditional independence gives the product law
for all vertices. The master data do not depend on the thinning coins.

\subsection{Coupling complete histories}\label{sec:coupling}

The proof can now align the two histories before the next corruption.
Only in the comparison do we sample possible future explanations at
response time from the original inputs already present. Given the data on
which their algorithms depend, the coins drawn early are independent and
unused. This preserves the simulator marginal. The actual simulator can
wait until disclosure.

For a new core off $\mathsf{Bad}$, the
passed side has the ordinary law and opposite targets have agreement $5/8$.
Conditional on placeholders, targets, accepted keys and the chosen test, the
transformation of fresh mask and protection tapes is a permutation. Consequently
the final tapes are uniform even jointly with the conditioned data. Outside swap
failure their packet is identical to the placeholder packet. The conditional
three-bit tapes give the last row of Section~\ref{sec:reference}. The preserved
case uses ordinary chosen votes and the opposite flag law, with changes confined
to flag-zero vertices of the unchanged core. This reasoning requires nothing
about the new master keys of a preserved request.

When both parties are honest, Section~\ref{sec:votes} accounts for the
chosen flag-one vertices. Opposite flag-one vertices remain fair. At all
flag-zero vertices the local permutations use targets of agreement
$3/4$. These vertices never appear among the actual or hypothetical local marks.
Thus changes cannot alter any already disclosed vote needed by a receiver. Even
if a later corruption decision depends on the whole reply, the comparison aligns
the \textbf{same packet and its final tapes} before making that decision. No
independence of the decision from the packet is needed.

If the sender is corrupt at delivery, the actual candidate used by the
functionality has precisely the reference state law. Its deterministic decoding
on that packet is the reference output. The other candidate is private and never
selected or shown, and the functionality discloses no unselected candidate. Its
computation may therefore be marginalized, with sampling failures charged for
both. If an honest reply was replaced the candidate law still uses the original
input and placeholders. For delivery while both are honest the actual marked
votes in $\mathcal J$ have agreement $5/8$ independently given the pre-response
data and marks. The count and decoding bounds of~\eqref{eq:correctness} apply.
We count failures of the mark bounds at generation and reply failures at
readiness, whether or not release follows. This covers an output observed before either
corruption. Pre-response, pending and already disclosed histories are aligned by
the exact replays in Section~\ref{sec:simulator}.

By Section~\ref{sec:model}, aligning these classical records at all activations
leaves the same subnormalized exterior quantum state on the common part,
including its entanglement with the environment. We obtain
\begin{equation}\label{eq:simulation}
  |\Pr[\mathsf{Ideal}^\infty=1]-\Pr[\mathcal J^\infty=1]|
  \le p_{\mathrm{bad}}^\infty+\eta_{\mathrm{sim}},
\end{equation}
where $\eta_{\mathrm{sim}}$ covers unavailable free local columns, missing swaps
and the correctness events in~\eqref{eq:correctness}, but no sampling caps.
Returning to finite experiments costs at most $T\epsilon$ for each of the two
endpoints and another $T\epsilon$ to replace the uncapped monitor probability by
its capped counterpart. In particular,
\[
  \left|\Pr[\mathsf{Ideal}^{\mathrm{cap}}=1]-\Pr[\mathcal J^{\mathrm{cap}}=1]\right|
     \le p_{\mathrm{bad}}^{\mathrm{cap}}+\eta_{\mathrm{sim}}+3T\epsilon.
\]
These three charges belong to the first row of the statistical ledger in
Section~\ref{sec:budget}.

\section{\texorpdfstring{F\kern0.04em r}{Fr}om the reference experiment to real parties}\label{sec:hybrids}

The reference experiment need only explain the actual receiver state. This
lets us remove the simulated slots before discarding the secret data used
to generate them. Let $\mathcal J_0$ be $\mathcal J$ with uniform $A$ and no
monitor, still using~\eqref{eq:public}. The statistical comparisons start at
$\mathcal J_0^\infty$ and use uncapped laws. Section~\ref{sec:reduction}
restores the caps at each endpoint and supplies the computational transitions.

\begin{enumerate}
\item \textbf{Master slots.} Fix $A$, the prefix at slot generation, $R_p$ and
the actual choice. The marked sublaw of preimage and column has mass $3/4$ with
the real conditional distribution by~\eqref{eq:gamma}. Let $\mu_C$ denote the
image of uniform $C$ under $A$, $\rho$ the unconditional chosen column law, and
$U_0$ uniform. Here $\rho$ is the image of $\Omega$ or its reflection translated
by $T_p$. The unmarked sublaw is $\rho-(3/4)\mu_C$. Its half-$\ell_1$ difference
from $(1/4)U_0$ is at most
\begin{equation}\label{eq:slots}
  \delta_A+(3/4)\delta_A.
\end{equation}
Both marked and unmarked conditional tape kernels are the real ones. The opposite
column follows by~\eqref{eq:master}. No hypothetical opposite preimage remains in
the continuation. Once all slots follow the real rule we can forget every
$R_p$ and no longer need the $J_i$ after setup.
\item \textbf{Local columns.} With the actual local marks fixed at generation,
we replace each image whose preimage is absent from the actual tape by an
independent uniform column at cost at most $\delta_A$ per column. The columns
themselves are the literal tapes. Marked vertices do not change. Authentication,
circuit evaluation and the rest of the request all use the resulting core.
The continuation, including the later private tree, is common to both laws;
we never condition on a later decision to preserve the core.
\item \textbf{Flags.} Given the actual marks, every remaining dependence on an
undisclosed flag before a vote has disappeared. On the chosen side a mark has
probability $1/4$ and forces flag one. Given no mark, the probability of flag one
is $1/3$. On the opposite side the probability is $1/2$. These conditional laws
are independent across vertices. Even an opened receiver tape contains no further
information about the flags, since all unmarked~tapes use the same kernels. For
an unmarked chosen vertex and an opposite vertex respectively,
\[
  \tfrac13\tfrac38+\tfrac23\tfrac34=\tfrac58,\qquad
  \tfrac12\tfrac12+\tfrac12\tfrac34=\tfrac58 .
\]
The remaining cases already use $5/8$. A flag affects at most one response, even
after replacement. Integrating it at use therefore gives independent ordinary
votes with uniform three-bit tapes. This argument holds branchwise for a quantum
exterior by the same unused-coin argument as Section~\ref{sec:votes}. Conditional
mark tapes likewise give the real fair bits.
\item \textbf{Public matrices.} Given $A,E,v$, each of the $DM$ columns
in~\eqref{eq:public} is an independently seeded binary image plus a fixed
translation. All downstream uses of $Q_i$ now require only their public entries.
Replacing them by independent uniform columns costs at most $DM\,\mathbb
E\delta_A$. The ordering matters because~\eqref{eq:lift} had previously required
the hidden $J_i$.
\end{enumerate}

Call the result $\mathcal W_E^\infty$. It uses uniform $A,Q_i$, an honest private
tree and a genuine private $E$. All real-party algorithms now run as specified
except that honest wire columns come from encrypting the certified assignment.
Their receiver tapes are still literal transmitted columns. Neither $v$ nor any
integer root preimage is used.

The next computational step makes $E$ uniform, giving $\mathcal W_U^\infty$.
At fixed $E$ each
transmitted wire column is now within $\delta_E$ of uniform by~\eqref{eq:image},
for each assignment bit including every public check. The encryption seed is
fresh and never disclosed. We replace those columns at generation. All uses in the
actual parties depend only on the resulting columns. Private tree work can be
retained for this comparison and then discarded, since it has no remaining effect
except through the root. Finally at fixed uniform $L$ we replace its $4D$
independently seeded root entries by uniform $D$-bit strings
using~\eqref{eq:image}. The resulting experiment is exactly
Section~\ref{sec:real}, with a fully independent uniform CRS. The estimates are
summed at fixed matrices as in Section~\ref{sec:parameters}. No statistical step
is a computational hybrid per session.

\section{Single-execution security reduction}\label{sec:reduction}

Two changes of matrix law remain, along with the possibility that extraction
fails at some acceptance. The first two contributions have a common
orientation; the third concerns a single event over all transfers. Write
$d$ for a \textbf{signed} LWE-minus-uniform probability difference. All
executable tests cap sampling. A failed auxiliary draw stops a reference
or wire test. A stop without a result or a missing decision gives zero
before any sign complement. Cap exhaustion before a monitor hit is not a
hit. The comparisons occur in this order:
\[
  \mathsf{Ideal}\ \longleftrightarrow\ \mathcal J
  \ \xrightarrow{A}\ \mathcal J_0
  \ \xrightarrow{\mathrm{stat}}\ \mathcal W_E
  \ \xrightarrow{E}\ \mathcal W_U
  \ \xrightarrow{\mathrm{stat}}\ \mathsf{Real}.
\]

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}lY>{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\toprule
Comparison & Information used, in order & Charge or signed gap \\
\midrule
$\mathsf{Ideal}\leftrightarrow\mathcal J$ & $\mathcal J$, not the simulator, sees inputs at arrival. & $\eta_{\mathrm{sim}}+p_{\mathrm{bad}}^{\mathrm{cap}}+3T\epsilon$ \\
\quad First hit in $\mathcal J$ & $D_F$ keeps local $s,v$ and tree; withhold $y$ until selection. & $p_{\mathrm{bad}}^{\mathrm{cap}}\le(10/9)d_F+T2^{-15D}$ \\
$\mathcal J\to\mathcal J_0$ & $D_A$: no monitor or $s$; retain $E,v,J_i$ and tree for lifts. & $d_A$ within $m\epsilon$ \\
$\mathcal J_0\to\mathcal W_E$ & Actual slots first; drop lifts, replace hidden locals, integrate flags, then replace $Q_i$. & Statistical; caps $\le 2T\epsilon$ \\
$\mathcal W_E\to\mathcal W_U$ & $D_E$: tree, assignment, uniform $A,Q_i$; no $v$. & $d_E$ within $m\epsilon$ \\
$\mathcal W_U\to\mathsf{Real}$ & Replace wires, drop tree work, then root at fixed $L$. & Statistical; caps $\le 2T\epsilon$ \\
\midrule
Selector & $(2,2,3,1)/8$ on $A,E,F,0$; flip only $A,E$ together. & $|d_A+d_E|$; $K=4$ by~\eqref{eq:selector} \\
\bottomrule
\multicolumn{3}{@{}p{\linewidth}@{}}{Statistical interiors are uncapped. Each endpoint costs at most $T\epsilon$ for caps; the first row counts two endpoints and the monitor conversion. Matrix gaps are left minus right on capped endpoints. The exceptional clock branch replaces the selector without interaction.}
\end{tabularx}
\end{center}

\subsection{Three uses of the assumption}\label{sec:tests}

Each test runs in place of the others, not after them. They take the same
input format; a shorter test reads a prefix of the rows.

\begin{itemize}
\item \textbf{$D_A$.} The test transposes $m$ challenge rows with right sides
into the columns of $A$. It generates the rest of setup locally, runs
$\mathcal J$ once without monitoring and returns the environment decision.
Computing~\eqref{eq:lift}
needs only the other local secrets. With experiment names standing for output-one
probabilities, $|d_A-(\mathcal J-\mathcal J_0)|\le m\epsilon$ by the implemented
error estimate.
\item \textbf{$D_E$.} Here $m$ transposed challenge samples form the private
$E$, with uniform $A,Q_i$. The test generates the tree and runs the
wire-encrypting experiment once. This needs only $E$, the assignment and
fresh encryption seeds. The output is the environment decision, so
$|d_E-(\mathcal W_E-\mathcal W_U)|\le m\epsilon$.
\item \textbf{$D_F$.} Only the transposed public row vectors of $16D$
challenge samples enter $L$. The right sides $y$ remain unused until the
comparison below has finished. The test generates everything else in
$\mathcal J$ locally, including the trapdoors. It monitors acceptances and
stops at the first $\mathsf{Bad}$ acceptance or at termination.
\end{itemize}

The last test need not predict which transfer will first prevent extraction.
At $\mathsf{Bad}$, for each predicate more than half the slots on
each side are restricted. The two index sets must intersect. By~\eqref{eq:master}
and the free-column implication of Section~\ref{sec:evaluation}, this forces
$a_p=0$. This holds for every predicate. Decoding all wire columns once with
the local $v$ therefore gives a valid certificate. The authenticated string is new. A
different name changes the encoding, and a prior honest request at this name
would have had a different core by classification. This argument handles any
dependence of the accepted classical bytes on prior corruptions and on quantum
memory.

The fresh certificate lemma of Section~\ref{sec:authentication} now applies. Except for the
guesses in~\eqref{eq:guess}, the comparison yields two distinct binary
compression inputs of equal image. Denote their difference by $z$ and the
probability of this outcome in the finite monitor by $p_z^{\mathrm{cap}}$. We
have $Lz=0$, $\|z\|_1\le16D$ and a unit entry. With $T$ bounding all allocations
as in Section~\ref{sec:resources},
\begin{equation}\label{eq:fresh}
  p_{\mathrm{bad}}^{\mathrm{cap}}\le p_z^{\mathrm{cap}}+T2^{-15D}.
\end{equation}
The output of $D_F$ is zero in the absence of such an outcome and otherwise the
indicator of $|z^Ty|_q\le16Dt$. Indeed the selection history including any
residual quantum system is independent of the right-side randomness conditional
on $L$. Both challenge modes have exactly the same selection law. In the genuine
law the secret term cancels and all involved errors are supported within $[-t,t]$
except with probability $16D\epsilon$. In the uniform law the scalar is uniform
by the unit entry. Hence
\begin{equation}\label{eq:monitor}
  d_F\ge \left(1-16D\epsilon-\frac{32Dt+1}{q}\right)p_z^{\mathrm{cap}}
  \ge \tfrac9{10}p_z^{\mathrm{cap}} .
\end{equation}
The last inequality follows directly from $q\ge2^{66}n^8j^6$, $D\le12nj$
and~\eqref{eq:parameters}. The uniform probability is multiplied by the selection
mass. No trial chooses a session, digest, path position, event time or winning
side in advance. The monitor uses only measured protocol records, its own private
tree and local setup data.

\Needspace{17\baselineskip}
\subsection{Statistical ledger}\label{sec:budget}

Unlike the signed gaps, sampling and decoding errors can accumulate with
the number of transfers. Let $T\ge1$ be the deterministic bound for one
execution defined in Section~\ref{sec:resources}. Each listed count across
all interleaved names is at most $T$ on any branch. The table gives
conservative bounds in units of $\epsilon$.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}Yr@{}}
\toprule
\textbf{Source} & \textbf{Upper bound} \\
\midrule
Auxiliary sampling caps, both candidate states, and passage to and from uncapped comparisons & $32T$ \\
Flag-zero vertices without a free column and unavailable encoding swaps & $2T$ \\
Local count, vote, master count and protected-bit errors in~\eqref{eq:correctness} & $4T$ \\
Slot sublaws~\eqref{eq:slots}, hidden local columns and the columns in~\eqref{eq:public} & $4T$ \\
Wire columns and root entries & $2T$ \\
Two imported genuine matrices and~\eqref{eq:fresh} after using~\eqref{eq:monitor} & $4T$ \\
\bottomrule
\end{tabularx}
\end{center}

For the first row, $T$ bounds the number of calls, including preparations of both
possible receiver states, not the number of attempts in an unlimited draw.
The first failed capped call costs at most $T\epsilon$ per comparison. The passage
from~\eqref{eq:simulation} to its finite form costs $3T\epsilon$: two endpoints
and precisely the comparison
$|p_{\mathrm{bad}}^\infty-p_{\mathrm{bad}}^{\mathrm{cap}}|\le T\epsilon$. The two
statistical blocks of Section~\ref{sec:hybrids}, from $\mathcal J_0$ to $\mathcal
W_E$ and from $\mathcal W_U$ to $\mathsf{Real}$, need at most four more endpoint
charges in total. All intermediate conditional tapes are analyzed within the
uncapped blocks. They disappear when their resulting fair bits become ordinary
real draws. Thus even seven charges fit the $32T\epsilon$ allowance.
Equations~\eqref{eq:fresh} and~\eqref{eq:monitor} are already finite and require
no additional monitor conversion.

The second row counts all generated flag-zero vertices and all encoding blocks
where a swap might be needed, before adaptive selection. The third uses two
charges per bit position, one per predicate per generated request and one per
protected bit. The fourth counts $7/4$ per slot and one per other column. The
last row uses $m\le T$ and $2^{-15D}\le\epsilon$. The true challenge tail
inside~\eqref{eq:monitor} already contributes to the coefficient there.

With $C_0=1000$, triangle inequality for~\eqref{eq:simulation} and the
statistical changes, retaining the \textbf{signs together} on the two matrix
changes, gives
\begin{equation}\label{eq:ledger}
  \Delta\le |d_A+d_E|+\tfrac{10}{9}d_F+C_0T\,2^{-4D}.
\end{equation}
In particular there is no polynomial multiplier on a computational term, and no
square root of a computational advantage. The simultaneous exterior state
comparison in Section~\ref{sec:model} was needed only for the statistical terms.

\Needspace{23\baselineskip}
\subsection{Exact constant and one invocation}\label{sec:selector}

To absorb the statistical term without a second execution, we adapt the
probability calculation of Wu and Peng~\cite[Section~10.2]{WuPeng}.
The bound in~\eqref{eq:main} has no additive term. The calculation uses
the unconditioned row law of ordinary LWE. When $C_0T2^{-4D}\le2^{-D}/4$, let
$D_0$ be the indicator that the first public vector is zero and its response has
centered magnitude at most $t$. This branch has no interaction. Its signed gap
satisfies
\[
  d_0\ge q^{-n}\big(1-\epsilon-(2t+1)/q\big)\ge 2^{-D}/2 .
\]
Thus the additive term in~\eqref{eq:ledger} is at most $d_0/2$. With one $m$-row
input, use three fair selector bits and the following distribution. Here
$m\ge16D$.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lccl@{}}
\toprule
\textbf{Branch} & \textbf{Probability} & \textbf{Output for sign $+$} & \textbf{Output for sign $-$} \\
\midrule
$D_A$ & $2/8$ & decision & complemented decision \\
$D_E$ & $2/8$ & decision & complemented decision \\
$D_F$ & $3/8$ & monitor bit & monitor bit \\
$D_0$ & $1/8$ & indicator & indicator \\
\bottomrule
\end{tabular}
\end{center}

Complement the entire decision, including any default. For the sign for which
$\sigma(d_A+d_E)\ge0$ the signed gap is
\begin{equation}\label{eq:selector}
  \tfrac14\left(|d_A+d_E|+\tfrac32 d_F+\tfrac12d_0\right)
  \ \ge\ \Delta/4 .
\end{equation}
The sign indexes two fixed circuits. This gives the maximum formulation without
requiring any advice about the environment. For a single oriented circuit the
sign bit may depend on the fixed instance of the security comparison but never on
the challenge or a measurement of the supplied advice.

For completeness, if the clock comparison fails then $T>2^{3D}/(4C_0)$. In this
exceptional case both tests use just the same public-row accounting event on the
first all-zero vector among $4\cdot2^D$ rows, with output zero if absent. Its
mass is at least $1-e^{-4}$ and the conditional gap is above $9/10$. This
suffices since $\Delta\le1$. This clock branch is selected \textbf{before}
requesting rows. Reading these rows costs $O(D^2 2^D)=O(T)$ there. The row count
is polynomial in the clock when used, and the branch never occurs beyond a finite
prefix for any fixed polynomial clock. Equivalently~\eqref{eq:ledger} always uses
just $m$ rows and~\eqref{eq:main} with $m$ rows holds for all sufficiently large
parameters without this convention.

A selector runs just one branch. No circuit evaluates either pair of
probabilities, no baseline execution is needed, and the selector does not consume
or duplicate the quantum auxiliary input. For every fixed polynomial clock the
assumed hardness for the two QPT tests makes~\eqref{eq:main} negligible. This is
the claimed computational quantum-UC quantifier order.

\section{Resources and scope of tightness}\label{sec:resources}

The advantage bound compares one execution with one test. Its time cost
includes the work of honest parties, not just that of the exterior machines.
Our hybrid classical-control quantum clock counts gates, measurements and
quantum register transfers for the exterior and classical operations on
$O(k+\log T)$-bit words, including indices and residues, for ordinary work.
Long integers incur their word cost, bit strings their storage or processing
cost, and fair draws their cost in words. The algorithm needs no coherent
random access to its classical tables.

\Needspace{10\baselineskip}
The tests must fix $T$ before requesting any challenge rows. The public
exterior clocks of Section~\ref{sec:instruments} bound the packet and circuit
sizes, since the unary length fields bound even the largest permitted
request. We count one setup and public compilation, then sum polynomial
worst-case costs for the bounded activations and their induced local actions,
including every environment activation. Work includes the finite attempt
limits; the comparison laws count calls, not unbounded retries.
This gives a computable polynomial overestimate;
it does not require maximizing over quantum branches, observing a run or
knowing the auxiliary state. Only the tests use it to choose the row count.

Thus $T$ bounds one \textbf{complete} worst-case clocked real execution,
including deterministic public preprocessing, setup, the two exterior machine
clocks, communication, honest activations, logging and disclosures. For
specificity we precompile the gate list of Section~\ref{sec:evaluation} once,
including explicit public inputs and full ripple additions, and the field
representation of Section~\ref{sec:masks}. No new public randomness or trust is
involved. The sum covers all allowed numbers and sizes of activations, even
on atypical schedules. One bound serves all comparisons. It includes all
columns, tree positions, possible capped draws,
master coordinates, votes, encodings, protected bits, predicate occurrences, bit
positions, packet lengths, generated requests and actual or candidate state
preparations used in Section~\ref{sec:reduction}. One may increase the envelope
by an absolute factor for those counts. The following bounds show that this
convention fits ordinary work.

\begin{itemize}
\item There are $D^2$ opening checks on a path, each with a $16D$-bit input and
$D$ bits of accumulators. Explicit schoolbook conditional additions write
$\Omega(D^4)$ gate entries in the public verifier. Internal labels require
another $O(D^4)$ gates since each of $D$ banks has $4D^2$ bits, split into $O(D)$
compression blocks. Public multiplexing and checking fit this order. The $Q_i$
products take $O(D(n+1)mM)=O(D^4)$ words. Generating both genuine matrices, the
hashed root and reading a normal challenge fit this order. The Taylor
approximation in Section~\ref{sec:parameters} can use a common denominator
$(p+1)!n^{2(p+1)}$ and the recurrence for successive terms, with $O(p)$
operations on $O(p\log n)$ bits, plus a final division. Schoolbook cost is
$O(p^3\log^2 n)$. The table and normalization use $O((t+1)p^2)$ bit operations.
Both are $O(D^4)$.
\item A request and each complete validation evaluate all predicate programs
using full residue tables, with at least $q$ entries per scan and $O(qD)$ entries
per predicate. A node takes $O((n+1)M)$ words. Tracking~\eqref{eq:lift} adds
$O(DmM)$ per predicate. At most $O(NmD)$ extra words per predicate cover the
capped coordinate draws. Computing the numerator in~\eqref{eq:gamma} by ordinary
products, and using the dyadic comparison at every slot, cost at most $O((m\log
B)^3+Nm\log B)$ per predicate. All these additions fit the evaluation work
by~\eqref{eq:parameters}. Invalid packets rejected before evaluation need no
monitor work.
\item Generating a path with up to $D$ newly allocated banks, assigning variables
and validating a certificate take $O(D^4)$ apart from the public digest of the
actual core. Each variable encryption costs $O((n+1)m)$, with at most three
variable incidences per predicate and no unused variables. Store the used edges
as a prefix tree with first strings at completed digests. A single backward
comparison of digest computations costs at most the evaluations on the submitted
and one retained string. These are covered by ordinary request or validation
work. Prefix addresses require only the $D$ path bits.
\Needspace{9\baselineskip}
\item At most twice the ordinary worst-case number of local preimage column
products per request covers the two hypothetical sides. Even capped two-bit and
three-bit conditional draws at $O(D)$ per vertex fit the local-column or response
work. All protections, masks and reply tapes in a reduction are drawn once. The
reference decoder uses just the actual state. The first-event monitor adds a scan
of accepted columns and the assignment checks. Candidate decodings and tape
permutations used by the ideal simulator are polynomial and need no extra
exterior executions. Canonical name tries, activation-indexed logs and output
replay are charged to traffic and honest work.
\end{itemize}

\Needspace{10\baselineskip}
Thus a reduction has cost at most $cT$ for an absolute implementation constant
$c$ on this clock, also on the exceptional branch of Section~\ref{sec:selector}.
Its time divided by advantage for a suitable sign is at most $4cT/\Delta$ for
positive $\Delta$. If the uniform setup and public compilation are supplied for
free, add the explicit $O(D^4)$ preprocessing allowance when using that different
clock. The theorem gives no constant runtime comparison to the environment alone.
In particular the public construction and packet lengths are impractical. The
clock is used only to state finite bounds and choose a reduction input size.
Neither the setup string, the protocol nor the simulator fixes a bound on the
number of transfers.

\section{Related work}\label{sec:related}

For a reply still in transit, three distinctions matter: what a corruption
reveals, which transfers share setup, and whether the reduction accounts
for the entire interaction.

\subsection{Adaptive OT and reuse of the reference string}

Peikert, Vaikuntanathan and Waters~\cite[Theorems~4.1 and~5.2]{PVW} give a
two-message dual-mode framework for UC OT. Their security theorem specifies
static corruptions. The comparison uses their DDH instantiation, not the
lattice construction.
Brakerski and D\"ottling~\cite{BD} obtain two-message setup-free OT from LWE
with statistical sender privacy and game-based receiver privacy. These
guarantees differ from exposing complete tapes after adaptive corruption.

Benhamouda, Lin, Polychroniadou and Venkitasubramaniam~\cite{BLPV} give
classical two-round adaptive malicious UC OT, including an LWE route. Their
TCC paper, Section~2.4, uses independent local reference strings and leaves
a formal single-CRS proof for future work. Subsequent work addresses reuse
explicitly. Canetti, Sarkar and Wang~\cite{CSW} give adaptive DDH-based bit
OT, distinguish several string-OT variants and devote a section to a single
CRS across sessions. In the full paper, Theorem~6 concerns bit OT; the
single-CRS extension in Section~8 requires a list of subsession identifiers
before the string is seen. The two-round adaptive string protocol of
Theorem~1 uses a global programmable random oracle. These results appear in
the ASIACRYPT 2020 OT paper (ePrint 2020/545), not in the authors' NIZK
paper~\cite{CSWNIZK} (ePrint 2020/1212).

Quach~\cite{Quach} gives two-round LWE UC OT with a reusable CRS via dual-mode
encryption. The ePrint abstract specifies a subexponential modulus-to-noise
\emph{ratio}; the proceedings abstract says super-polynomial. Neither phrase
is a bound on the modulus alone. The static guarantee and the example
modulus are separate statements in Theorem~2.1 and Section~3.2 of the full
paper. Blazy, Chevalier and Vu~\cite{BCV} give
post-quantum lattice-based adaptive UC OT in the standard model with reliable
erasures. Here the entire state remains available for disclosure. Blazy,
Chevalier, Kakvi and Mallordy~\cite{BCKMgroup} obtain adaptive UC OT from
group actions, using a random-oracle component in their encryption construction.

\Needspace{10\baselineskip}
\paragraph{Other routes to two rounds.}
Canetti, Poburinnaya and Venkitasubramaniam~\cite{CPV} give two-round
adaptive multiparty computation (MPC) in the semi-honest case using
polynomially secure circuit indistinguishability obfuscation and injective
one-way functions. D\"ottling, Garg,
Hajiabadi, Masny and Wichs~\cite{DGHMW} transform elementary OT into
two-round malicious UC OT from CDH or LPN in the CRS model with static
corruptions (full paper, Theorems~10.4 and~10.12). Alamati, Montgomery, Patranabis
and Sarkar~\cite{AMPS} use indistinguishability OT with receiver oblivious
sampleability for two-round adaptive MPC from isogenies, LPN or CDH. These
are different starting assumptions and intermediate OT guarantees.

\Needspace{8\baselineskip}
\subsection{Tightness and quantum security}

Badrinarayanan, Masny and Mukherjee~\cite{BMM} already give a tight OT
reduction in the random-oracle model. Their target is the multi-user
security of public-key encryption. Our comparison instead measures the gap
for the entire interleaved service against one ordinary decisional LWE
challenge. In particular, neither the number of users nor the number of
transfers multiplies the computational terms in~\eqref{eq:ledger}.

Unruh~\cite{Unruh} develops quantum UC and a statistical lifting theorem.
In the full paper, Definition~3 fixes the corruption set. The OT of
Definition~21 and Theorem~27 uses ideal commitments and sends directly
in steps 1, 4, 8, 9 and 10 of Figure~4.
Statistical lifting alone does not justify lifting a computational adaptive
proof. We compare common exterior operators for statistical steps and run
the actual quantum machines for computational steps. Fehr, Katz, Song,
Zhou and Zikas~\cite[Section~4, Theorem~2]{FKSZZ} give a feasibility
equivalence under their stated assumptions and class of tasks. Bit OT is
nontrivial in that classification. Quantum computation alone does not remove
the setup issue; our ideal simulator supplies the public CRS interface.

Bartusek, Coladangelo, Khurana and Ma~\cite{BCKM} construct simulation-secure
quantum OT from quantum-hard one-way functions using quantum communication.
The plain protocol uses superconstant rounds and supports sequential
composition; the separate constant-round sketch uses a nonreusable CRS.
Grilo, Lin, Song and Vaikuntanathan~\cite[Theorem~1.3 and Section~2]{GLSV}
give plain-model stand-alone OT in MiniQCrypt and outline a constant-round UC route
with a CRS. They assume static corruption and use quantum communication
with more than two messages. Colisson, Muguruza and Speelman~\cite{CMS}
give a generic zero-knowledge compiler with several tradeoffs. Their
two-message quantum instantiation uses superposition-accessible random
oracles. Their model is static quantum stand-alone with sequential
composition; they discuss UC as an open direction (Sections~1.4, 2 and 5,
Corollary~5.2 and Figure~1).

D\"ottling et al.~\cite[full version, Construction~3 and Theorem~10]{QDM} study everlasting
security in the quantum decoherence model. Their two-message OT uses a
quantum random oracle and the CRS of a classical base OT. Corruptions are
static, malicious for the sender and semi-honest for the receiver.
Our adversary remains computationally
bounded but may act maliciously on either side. Bartusek and Januzelli~\cite{BJ}
identify quantum-UC extraction barriers for particular compilers, including
Masny--Rindal OT, alongside separate game-based results. This is not a
general impossibility for CRS OT. Our simulator uses measured master
columns and setup secrets, with a separate preserved-core case, rather
than an oracle-query extractor.

Static corruptions, message counts, oracle access and noise ratios qualify
different results in this comparison. An asymptotic theorem without an
explicit one-execution loss gives no lower bound on alternative reductions.
Equations~\eqref{eq:ledger} and~\eqref{eq:selector} give an upper bound for
our reduction. We claim neither optimality of the constant four nor
historical priority.

\Needspace{24\baselineskip}
\appendix
\section{Scope of the service}\label{sec:scope}

The receiver learns a classical string. The quantum part of the claim
concerns what the exterior machines can retain while the messages are in
transit. Changing either side of this distinction changes the task.

\subsection{Unknown quantum inputs}

Suppose a stronger functionality delivers the selected unknown qubit intact,
including entanglement with an external register. An environment prepares
\[
  |\Phi\rangle_{DX}=(|00\rangle+|11\rangle)/\sqrt{2},
\]
keeps $D$, supplies $X$ as sender input zero and gives an independent fixed
state as input one. It selects zero and projects the returned qubit $Y$ onto
$|\Phi\rangle_{DY}$. Both parties are honest, delivery is prompt and the
receiver has no initial entanglement. The ideal quantum transfer passes
with probability one.

Even with local quantum processing, classical channels and shared public
randomness cannot do this without shared entanglement. Initially the
receiver is separable from the sender and reference. Local operations on a
product term preserve the product form on each outcome. Classical messages
select further local operations, and mixtures preserve separability.
Induction through the messages and tracing out the other systems therefore
yield a separable state on $D,Y$. For each product of density operators,
\[
  \langle\Phi|\rho\otimes\tau|\Phi\rangle
    =\tfrac12\operatorname{tr}(\rho^T\tau)\le\tfrac12.
\]
The bound extends to mixtures. Rejecting missing outputs also covers a
stalled protocol. Thus even honest correctness fails for that stronger
channel. Measuring the sender's register or re-encoding a delivered string
in the computational basis cannot supply the missing entanglement. This
argument does not cover quantum communication or pre-shared entanglement.
It does allow a reference correlated with a measured classical input, as
in Section~\ref{sec:model}.

\subsection{Why the comparison includes the exterior state}

Identical transcripts can accompany $|0\rangle$ in one execution and
$|1\rangle$ in the other. A final basis measurement then distinguishes them
perfectly. The matching histories in Section~\ref{sec:instruments} carry a
common positive operator, not just a common probability. Conversely,
measuring a query to a coherent honest-party oracle could disturb a
superposition. We give no such oracle. The simulator never measures a
malicious machine's private state, and honest parties disclose classical
tapes, not purifications of the channels or the setup service.

\subsection{Setup, acceptance and readiness}

\paragraph{Setup.}
The real setup of Section~\ref{sec:real} is one independent uniform draw.
The simulator generates a genuine $A$, the correlations in~\eqref{eq:public}
and a private tree. This algorithm cannot prescribe those relations for an
independent pre-existing string. The claim is therefore about a reusable
simulatable CRS, not setup-free or global-setup UC~\cite{FKSZZ}.

\paragraph{Before acceptance.}
A newly corrupted receiver can replace a pending request. Fixing the choice
irrevocably at private input would preclude the new-core pass of
Section~\ref{sec:pass}. After the pass the choice cannot change, just as
the sender stores its first accepted packet.

\paragraph{After readiness.}
In the opening example the network delays an honest reply until after
receiver corruption. The exposed tape lets it decode the recorded bytes.
Suppose the chosen string is a fresh uniform $\ell$-bit string, the ideal interface withholds it
through disclosure and the simulator has no other way to learn it. From
independent data a matching explanation predicts it with probability at
most $2^{-\ell}$, whereas real decoding succeeds up to the error
in~\eqref{eq:correctness}. This explains rule~2 in Section~\ref{sec:service}.
An interface already providing the value privately on corruption needs no
additional rule.

\paragraph{Pending replacement.}
A sender corrupted after an honest reply may replace the undelivered bytes.
The simulator explains the original reply using the original pair, then
uses two classical candidate decodings for actual delivery. Freezing every
pending value despite source corruption would require a different network
rule.

\subsection{Order of the comparisons}

Giving an unknown-secret $A$ to the ideal simulator would prevent its
freeness tests and sender tape changes. Instead $\mathcal J$ draws the final
votes from actual inputs. Introducing an unknown-secret $E$ before removing
\eqref{eq:public} would leave no known $\beta$ for the root preimages. The
order is therefore master slots, then $Q_i$, then $E$. Treating an unchanged
core with altered wire or master data as a fresh authentication would also
invalidate~\eqref{eq:fresh}. That case uses the original local flags.

As in the single-execution comparison of Wu and Peng~\cite{WuPeng}, the input
law is the original unconditioned row law. Amplification by independent
executions would require fresh copies of an unknown state. The mixture in
Section~\ref{sec:selector} selects one branch before interaction. Its maximum
over signs does not provide a uniform procedure for learning the better
sign from the supplied register. Equation~\eqref{eq:ledger} isolates the
statistical errors before their absorption.

\subsection{Why the two messages are ordered}

In a simultaneous exchange suppose the sender forms its only classical
packet from its input, public setup and private tape alone, before any
receiver-dependent information can reach it. For fixed values of these
three arguments the packet is identical for both choices and every
receiver tape; equality of marginal laws alone is not the hypothesis.
Assume independent private randomness, no additional correlated setup and
honest correctness error at most $\delta$ for either choice. A corrupt receiver can run both
honest local computations on the same sender packet with independently
generated tapes. Each marginal is correct, so both values are recovered
with probability at least $1-2\delta$, without assuming independent successes.

An environment privately selects two independent fair bits, fixes this one
corruption, permits all deliveries and checks both recovered bits without
providing feedback. One ideal pass leaves one independent bit unknown,
giving success at most $1/2$. This excludes a single simultaneous exchange
of this kind for negligible error. It uses classical copyability and gives
no general bound for quantum packets.

\subsection{Reproducibility and limits of the checks}

The ten groups of deterministic checks invoked by
\texttt{python3 -I -B -W error verify.py} use integers, rational arithmetic
and finite enumeration to test parameter
inequalities, sampling, image and slot laws, certificates, public evaluation,
pad permutations, threshold masks, vote laws, quantum comparisons and
reduction accounting. The program writes only to standard output. It does
not instantiate the full protocol, establish LWE hardness or formally prove
the UC theorem. The proof in Sections~\ref{sec:model}--\ref{sec:resources}
returns to the reply in transit: the network already has both messages,
but the order in which the parties must explain them can still depend on
the environment's quantum memory.

\section*{Author contributions and use of AI}
\addcontentsline{toc}{section}{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}